\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,top=1in,bottom=1.05in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
 pdftitle={A tight Omega(log k / log log k) integrality gap for the earthmover and metric relaxations of 0-Extension},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Integrality gaps, graph lifts and metric partitions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\vspace{-2.2em}A tight \(\Omega(\log k / \log\log k)\) integrality gap for the\\
earthmover and metric relaxations of 0-Extension}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For every sufficiently large \(k\), the earthmover and metric LPs for 0-Extension both have integrality gap \(\Theta(\log k/\log\log k)\) on instances with exactly \(k\) terminals.
This matches the rounding bound of Fakcharoenphol, Harrelson, Rao and Talwar.
With terminal aspect ratio at most \(R\), the two worst-case gaps have orders
\(\min\{\log k/\log\log k,\sqrt R\}\) and
\(\min\{\log k/\log\log k,R\}\), respectively.
For each pair of parameters one instance attains both lower bounds up to constants.
We build a sequence of graph lifts of increasing height but put all nonterminal cost on the finest edges. A scalar variation bound on each subtree and fine partitions of small balls exclude intermediate spread on cheap edges. This lets us charge the loss of spread to the first expensive edge on a random path, with no loss proportional to the height.
\end{abstract}

\section{Introduction}
In 0-Extension one assigns each vertex of a weighted graph to a terminal, keeping the terminals fixed. An edge incurs its weight times the distance between the two assigned terminals. How much can one save by allowing a vertex to split its assignment among several terminals?
The earthmover relaxation permits such a split and transports mass optimally across each edge. The metric relaxation allows any consistent system of pairwise distances extending the terminal metric.

C\u{a}linescu, Karloff and Rabani~\cite{CKR} showed that the metric
relaxation can save a factor of order \(\sqrt{\log k}\).
Fakcharoenphol, Harrelson, Rao and Talwar~\cite{FHRT} bounded the loss
in rounding this LP by \(O(\log k/\log\log k)\). Karloff, Khot, Mehta
and Rabani~\cite{KKMR} proved an \(\Omega(\sqrt{\log k})\) gap even for
the stronger earthmover relaxation. Schwartz and Tur~\cite{ST} raised
the metric lower bound to \(\Omega((\log k)^{2/3})\).

The closest lower bound for the earthmover LP is due to Chen and
Zhu~\cite[Theorem~1]{CZ}. For each fixed \(0<\varepsilon<1\), they
obtain \(\Omega_\varepsilon((\log k)^{1-\varepsilon})\) for arbitrarily
large \(k\). Their tower has a fixed height \(t\), with exponent
\((t-1)/(t+1)\) and constants depending on \(t\).
No fixed height reaches the rounding bound. Allowing the height to grow requires control
of both the geometry of the lifts and the loss at each transition.

\paragraph{The two relaxations.}
We use base-two logarithms unless indicated otherwise.
For a finite graph with nonnegative edge costs \(w\), terminals \(T\) and
terminal metric \(D\), write \(I\) for the minimum of
\(\sum_{uv}w_{uv}D(f(u),f(v))\) over maps \(f\) into \(T\) fixing \(T\).
The earthmover LP, of optimum \(E\), assigns a law
\(\mu_v\) on \(T\) to every vertex, with \(\mu_x=\delta_x\) at a terminal,
and replaces each edge distance by the minimum transport cost over couplings \(\pi\) of its endpoint laws \(\mu,\nu\),
\[
 W(\mu,\nu)=\min_{\pi}\sum_{x,y}\pi(x,y)D(x,y).
\]
There is a separate plan on each edge. Requiring the same vertex law
on all incident edges makes this a finite LP with a compact feasible set.
Write \(P\) for the minimum weighted sum of distances over pseudometrics
on the vertices extending \(D\). Distances may vanish off the diagonal.
Truncating all distances at the diameter of \(D\) preserves feasibility
and cannot increase the objective, so this minimum is attained as well.

We have \(P\le E\le I\). Two plans sharing a marginal can be joined by
conditional independence over its positive-mass atoms. Taking expectations
of the triangle inequality proves it for \(W\). Point masses recover the
terminal metric and encode integral assignments. Mixing plans also
proves joint convexity of \(W\). We use no transport duality theorem.
Each integrality gap is the supremum of the corresponding ratio over
instances with positive relaxation value.

\begin{theorem}\label{thm:gap}
For all sufficiently large \(k\) there are instances with
\(k\) terminals for which
\[
 \frac{I}{E}\ \ge\ c\,\frac{\log k}{\log\log k}
\]
for an absolute \(c>0\). The same lower bound holds for \(I/P\).
Moreover, for all sufficiently large \(r\) the supremum of \(I/E\) over
\(K_r\)-minor-free cost graphs is at least
\(c'\log r/\log\log r\). The latter examples can
simultaneously have terminal metrics realized on \(K_r\)-minor-free graphs.
\end{theorem}

Write \(g(k)=\log k/\log\log k\) for \(k\ge4\). Theorem~\ref{thm:gap}
and the rounding bound of~\cite{FHRT}, reproved in
Section~\ref{sec:general}, put both general gaps in \(\Theta(g(k))\).
The lower bound has an absolute constant. For each fixed
\(\varepsilon>0\), its improvement over the power
\((\log k)^{1-\varepsilon}\) grows as
\((\log k)^\varepsilon/\log\log k\).

\paragraph{The effect of the terminal distances.}
What distinguishes the two LPs if their worst-case gaps have the same order?
Suppose the terminal metric has aspect ratio at most \(R\), meaning that
after scaling, all nonzero distances lie in \([1,R]\). For exactly \(k\)
terminals, Theorem~\ref{thm:aspect} gives
\[
 \sup I/E\asymp \min\{g(k),\sqrt R\},\qquad
 \sup I/P\asymp \min\{g(k),R\}.
\]
A single instance witnesses both rates for each \(k,R\).
The square-root upper bound for earthmover
rounding is due to Karloff et al.~\cite{KKMR}. Our lifts reach the full
gap already at aspect ratio \(O(g(k)^2)\). Lengthening only the terminal
attachments in the extending pseudometric makes the metric LP attain
the full gap at aspect ratio \(O(g(k))\). Both aspect ratio thresholds are necessary
up to constants. To attain both rates simultaneously we round to an
intermediate level of the lift before spreading mass back over its
descendants.

\paragraph{Other consequences.}
For growing \(r\), excluding \(K_r\) in either the cost graph or a graph
realizing the terminal metric gives an \(O(\log r)\) upper bound
(Section~\ref{sec:upper}). The lower bound under both restrictions
leaves a factor of order \(\log\log r\).
Section~\ref{sec:hardness} gives a conditional hardness consequence for
each fixed terminal metric supplied by the construction. None of the
LP bounds requires a complexity assumption.

\subsection*{Proof strategy}

We build on the expander extensions of Schwartz and Tur~\cite{ST} and the small-image partitions and cloud measures of Chen and Zhu~\cite{CZ}.
Our argument requires no estimates on the dependence of the constants in \cite[Sections~3--6]{CZ} on the height.
The change from a fixed height has two parts. First, each edge is subdivided into a constant number of steps before
taking a lift. Only the finest cost graph is charged. Uniformly sampling
a segment and then an edge in it gives a conditional average of the
normalized cost at the next finer scale. This avoids adding a separate
fractional cost for each level.

For an integral map, its labels on the descendants of a vertex form a
measure. We measure its spread by the mean distance to its best center.
A diffuse measure on a parent edge forces many diffuse measures on each
expanding pair of layers below it, unless the edge is expensive. The second ingredient is a dichotomy for the spread on a
cheap edge. At the corresponding scale, a small ball in the label
space admits much finer partitions than the arbitrary small sets used
in the first step. A scalar variation estimate on the whole subtree
then excludes intermediate spread. For this estimate we pass through
the internal bundle of smallest mean scalar cost. Thus a transition
from concentrated to diffuse laws in an expanding layer must cross
expensive edges. We stop at the first such edge, so its cost is paid once.

Two features of the argument explain the choice of scales. A height of order \(\log L\) suffices when a lift has \(2^L\) points per fiber. The number of terminals then has logarithm of order \(L\log L\), while the integral cost grows at least linearly in \(L\).
If a fixed fraction of the remaining paths could lose spread at every step for free, the fraction surviving to the bottom could tend to zero. Lemma~\ref{lem:stop} bounds the chance of losing spread entirely in terms of the chance of encountering an expensive edge at the same step.

\section{A uniform lift lemma}\label{sec:lift}

The base of a lift may already contain many more than \(2^L\) vertices. We therefore count bad configurations through one lifted vertex. This gives a single threshold for \(L\) that works at every level.

Fix integers
\[
 d=100,\qquad \Delta=2d,\qquad C=4096,\qquad H=1000.
\]
Let \(L\) be a sufficiently large integer and \(n=2^L\). An
\(n\)-lift of a finite loopless multigraph \(B\) replaces every vertex
by a fiber of \(n\) vertices and every edge by a perfect matching of
the corresponding fibers. Parallel edges are distinguished.

\begin{lemma}\label{lem:lift}
If \(B\) has maximum degree at most \(\Delta\), it has a
lift \(Y\) with both properties below. The lower bound on \(L\) is
independent of the size of \(B\).

\begin{itemize}
\item Every set \(U\) with \(|U|\ge2\) and at most \(n^{9/10}\) vertices
  per fiber spans at most \((1+C/L)(|U|-1)\) edges.
\item For each designated bundle of \(d\) parallel edges, its lifted
  bipartite graph on the two fibers has at least \(|S|\) edges
  from \(S\) to its complement for every \(|S|\le n\).
\end{itemize}
Here the designated bundles may be any pairwise edge-disjoint family fixed before the lift is chosen.

In particular the lift is simple for large \(L\), by the two-point case.
\end{lemma}

\begin{proof}
Start with independent uniform permutations for the matchings.
An event prescribing a consistent list of \(h\) distinct matching edges
has probability \(p=\prod_b 1/(n)_{h_b}\), with falling factorials,
where \(h_b\) counts prescriptions for base edge \(b\).
Join two distinct list events whenever their prescriptions touch a common lifted vertex. We claim this gives a \emph{lopsided dependency graph}. For any list event \(A\) and family of nonneighbors, conditioning
on avoidance of that family cannot increase the probability of \(A\)
when the conditioning has positive probability. Indeed, force each
prescribed permutation value in turn by swapping the images of its row and the row currently holding the prescribed value. When \(u\) rows of this permutation have already been
fixed, there are \(n-u\) possible previous positions of the new value,
each giving one preimage by reversing the swap. The resulting law
is therefore uniform conditional on the prescriptions. No previously present prescription of a
nonneighbor is destroyed. Both removed edges touch a row or column
specified by \(A\). Thus the probability of avoiding all the nonneighbors
conditional on \(A\) is at most the unconditional avoidance probability,
which proves the assertion by Bayes' rule.

\emph{The local lemma criterion.} Give each event
weight \(x_A=p_A\exp(h_A/1000)\). If every weight is at most \(1/2\)
and the sum of the weights touching any one vertex is at most \(1/4000\),
then
\[
 \prod_{B'\sim A}(1-x_{B'})\ge
 \exp(-2\textstyle\sum_{B'\sim A}x_{B'})\ge\exp(-h_A/1000).
\]
Inductively the conditional probability of any event given avoidance
of any set of other events is at most its weight. Indeed, first condition on avoiding the nonneighbors, which bounds the numerator by \(p_A\). Divide by the probability of avoiding the neighbors in the conditioning set given avoidance of those nonneighbors. The chain rule and induction on the size of the conditioning set bound this denominator below by the product of the corresponding \(1-x_{B'}\). The quotient is at most \(p_A\exp(h_A/1000)=x_A\). The base case is immediate. Positivity of the
conditioning probabilities follows at each size by that same chain
rule for smaller sizes. In particular all the events can be avoided.

\emph{Sparsity.} A violating induced graph has a violating connected
component, by summing the bounds on components. On \(m\ge2\) vertices
a connected violation contains a tree and
\[
 j=\lfloor C(m-1)/L\rfloor+1
\]
further edges. Forbid each such list on a set satisfying the fiber
cap. At a fixed lifted vertex, root the tree there. Its ordered shape
has at most \(4^{m-1}\) possibilities, by the up/down traversal word.
Each tree step has at most \(\Delta n\) choices. Given these vertices,
there are at most \(m\Delta n^{9/10}\) possible further edges, from which
we choose \(j\) without order. We count each list once, even if several
trees certify it. Rooting at the vertex whose load we are bounding
therefore covers all lists touching it. For a consistent list each permutation
has at most \(n^{9/10}\) prescriptions, so the weight is at most
\((2/n)^{m-1+j}\) for large \(L\). The sum at this vertex for size
\(m\) is bounded by
\[
 (8\Delta)^{m-1}
 \left(\frac{2\mathrm e\Delta m}{j}\,2^{-L/10}\right)^j
 \le (8\Delta)^{m-1}2^{-Lj/20}.
\]
We used \(m/j\le2L/C\) and the elementary binomial bound
\(\binom Nk\le(\mathrm eN/k)^k\), obtained by bounding the \(k\)-th
term of \((1+k/N)^N\le\exp(k)\).
Since \(Lj\ge\max\{L,C(m-1)\}\), each displayed summand is at most
\(2^{-L/40}(8\Delta\,2^{-C/40})^{m-1}\). The series tends to zero
uniformly in the base.

\emph{Expansion.} Take subsets of sizes \(a\le b\) on opposite sides
with \(a+b\le n\). A violation needs more than
\((d-1)(a+b)/2\) internal edges. Thus \(a\ge1\),
\(b\le1.03a\), and there are at least \(99a\) internal edges.
Forbid all specifications of \(99a\) such edges, counting either
orientation for the smaller side (use the inverse permutations when needed).
For fixed sides, choose \(99a\)
out of the \(100a\) row and matching positions. For a permutation
with \(u\) selected rows the sum of probabilities over the distinct
images in the larger side is \((b)_u/(n)_u\le(b/n)^u\), with zero
for \(u>b\). Consequently, for fixed \(a,b\) and orientation, the
weight sum for a bundle is at most
\[
 (\mathrm e n/a)^{2.03a}(100\mathrm e)^a
 (1.03a/n)^{99a}\exp(0.099a)
 \le (a/n)^{70a}.
\]
For the last bound use \(n/a\ge2\) and
\(\mathrm e^{2.03}(100\mathrm e)1.03^{99}\exp(0.099)<2^{26}\).
Summing over sizes tends to zero, for instance by splitting at
\(a=\sqrt n\) and using \(n^2\) choices. A lifted vertex belongs to
at most \(\Delta\) relevant bundles. Every forbidden event touches a vertex, so each individual weight is bounded by the sum there. The two weight sums meet the
local lemma conditions for large \(L\). This proves the lemma.
\end{proof}

An expanding bundle is connected, since otherwise a smallest component violates the boundary inequality. Until a ball has more than \(n\)
vertices its size grows by a factor at least \(g=1+1/d\) per step, since each new vertex receives at most \(d\) boundary edges.
Since \(g^d\ge2\), two balls of radius \(d(L+1)\) intersect.
Its diameter, even with two extra steps, is at most \(HL\).

\section{The graphs and their metrics}\label{sec:graphs}

Take an integer \(q\ge4\), to be fixed by absolute constants below.
The height is \(t=1+\lceil\log_q L\rceil\).
Start with \(G_t\), the lift from Lemma~\ref{lem:lift} of two vertices joined by
a bundle of \(d\) edges. For \(j=t-1,\ldots,0\), subdivide every edge
of \(G_{j+1}\) into a path of \(q\) segments. Leave its first and last
segments single and replace each of its \(q-2\) internal segments by
a bundle of \(d\) parallel edges. Apply Lemma~\ref{lem:lift} to this base to obtain
\(G_j\). All edges in these graphs have unit length. Write \(D_j\)
for their graph metrics. In the lift above an old edge, the fibers of
the path vertices will be called layers 0 through \(q\). Fibers at old
vertices are called corner fibers. Using single end segments keeps
the old degrees unchanged. New degrees are at most \(2d\), so the
degree hypothesis holds throughout.

For \(j<t\), every fiber of \(G_j\) has diameter at most \(HL\) in its graph.
Internal layers
participate in an expanding bundle. A corner fiber can use a single
matching into an internal layer and return. There are no isolated
vertices. Every path in the ordinary subdivision lifts from any
initial point, choosing any of the available matchings, and all
graphs are connected. Let \(p\) be projection to the ordinary
\(q\)-subdivision, with metric \(D_{\mathrm{sub}}\). Then
\begin{equation}\label{eq:1}
 D_{\mathrm{sub}}(px,py)\le D_j(x,y)
 \le D_{\mathrm{sub}}(px,py)+HL.
\end{equation}
The second inequality follows by lifting and then moving in the last
fiber. In particular, between descendants of old vertices the
projection lower bound is \(q\) times the distance of the old vertices.

\paragraph{Random projection to the preceding graph.}
For later use there is a random map from \(G_j\) to \(G_{j+1}\).
Project and round a point at position \(u\) along an oriented
subdivided edge to the far endpoint with probability \(u/q\), using
one uniform threshold per old edge and fixing corners. For adjacent
points the expected distance of rounded images is \(1/q\).
The triangle inequality along a path yields expected distance at most
\(D_j(x,y)/q\) for any pair. In every realization, with rounded points
\(x',y'\),
\begin{equation}\label{eq:2}
 D_j(x,y)\le qD_{j+1}(x',y')+HL+2q.
\end{equation}

\section{Partitions of small sets}\label{sec:partitions}

We will need a partition for the centers of the \(2n\) laws on a bundle. A set of this size might contain a whole fiber, beyond the sparsity guarantee of Lemma~\ref{lem:lift}. We partition near heavily occupied fibers after projection and use the sparsity estimate directly elsewhere.

Write \(T=V(G_0)\), \(D=D_0\), and
\[
 s_i=q^{i-1}L\quad(1\le i\le t),\qquad
 K=2C+32768,\qquad M=4H+10 .
\]

\begin{lemma}\label{lem:sets}
Each subset of \(T\) of size at most \(2n\) has, for
each \(i\), a random partition into sets of \(D\)-diameter at most
\(Ms_i\) with pair separation probability at most \(KD(x,y)/s_i\).
The constants are independent of \(q\) and \(t\).
\end{lemma}

\begin{proof}
We first record a forest argument. In a finite graph where
every nonempty vertex set \(U\) spans at most
\(\alpha(|U|-1)\) edges, \(\alpha=1+C/L\), one can sample an acyclic edge set, called a forest,
containing each edge with probability at least \(1/\alpha\).
To see this, for any nonnegative edge weights greedily add edges
in nonincreasing order unless a cycle results. At every prefix the
chosen edges span the components of that prefix, and the sparsity
inequality on each component shows that at least a \(1/\alpha\)
fraction of the prefix was chosen. Summing with coefficients equal
to successive weight drops proves the weighted assertion. The convex
hull of forest indicators is closed under decreasing nonnegative
coordinates by independent thinning. If the constant \(1/\alpha\)
vector were outside this hull, the vector from its closest hull point
to it would be nonnegative by thinning any excessive coordinate, and would strictly separate
it from the hull. Indeed differentiating squared distance on a segment
from the closest point \(y\) toward any hull point \(u\) gives
\(\langle x-y,u-y\rangle\le0\) for the target \(x\), whereas
\(\langle x-y,x-y\rangle>0\). This would
contradict the weighted assertion.

Root each sampled tree and cut edges whose deeper endpoint has one
uniformly chosen depth residue modulo \(L\). The components have
diameter at most \(2L\) and an original edge is separated with
probability at most \((C+1)/L\), counting omission as a possible cut.
The same bound times path length applies along every path of the graph.

Now consider \(Z\subseteq G_j\) with \(|Z|\le2n\), for \(0\le j<t\).
Set \(\rho=1/2048\) and let \(U\) be the closed \(\rho L\)-neighborhood
of \(Z\). The degree bound gives
\(|U|\le 2n\Delta^{1+\rho L}\le n^{1.01}\) for large \(L\).
Call a fiber heavy if it contains more than \(n^{3/4}\) points of \(U\).
Let \(A\) be the union of the whole heavy fibers and \(R=p(A)\).
Then \(|R|\le n^{0.26}\). In the ordinary subdivision of \(G_{j+1}\),
let \(W_0\) be the closed \(4\rho L\)-neighborhood of \(R\). It has
at most \(n^{0.26}\Delta^{1+4\rho L}\le n^{0.3}\) points.

Both \(G_j[U\setminus A]\) and the subdivision induced on \(W_0\)
satisfy the forest hypothesis. For the former this is Lemma~\ref{lem:lift}.
For the latter, every set of at most \(n^{0.3}\) original vertices
in \(G_{j+1}\) satisfies that lemma's sparsity bound. To check it
after subdivision, take a connected subgraph of the indicated size.
For a tree the bound holds directly. Otherwise remove leaves repeatedly.
The surviving connected graph of minimum degree at least two consists
of entire subdivided edges since intermediate vertices have degree two.
Suppress the subdivision vertices. The bound holds on the resulting
original subgraph. Restoring a subdivision vertex adds one vertex and
one edge, as does restoring a leaf, so the bound persists. Sum over
components.

Choose a uniform threshold in \([\rho L,2\rho L]\). Classify a point of
\(Z\) as near if its distance to \(A\) is at most this threshold, and far
otherwise. With \(A\) empty all points are far. Partition the far points
using the first forest construction. Partition the near points using
the forest construction on \(W_0\) applied to their projections. Use
disjoint part names for the two classifications. The diameter is at
most \((H+2)L\) by \eqref{eq:1}.

For two points at distance \(b\le\rho L\), the probability of different
classifications is at most \(b/(\rho L)\). If both are far, a shortest
path lies in \(U\setminus A\). If both are near, its projection lies
in \(W_0\) since the first projection is within \(2\rho L\) of \(R\).
The forest samples are independent of the threshold. Thus separation
has probability at most \((1/\rho+C+1)b/L\), which also suffices
when \(b>\rho L\).

To obtain the claim on \(T\), apply the random rounding of Section~\ref{sec:graphs}
successively up to \(G_{i-1}\), using fresh randomness, and partition
the resulting image there. Conditional on the image so far, the next expected distance is at most
\(1/q\) times the current distance. Pulling back gives the claimed probability.
By \eqref{eq:2} the pulled-back diameter is bounded by
\[
 q^{i-1}(H+2)L+(HL+2q)\sum_{a=0}^{i-2}q^a
 \le Ms_i .
\]
The sum is zero for \(i=1\). This proves Lemma~\ref{lem:sets}.
\end{proof}

\section{A local estimate for measures on an expanding bundle}\label{sec:local}

For a probability law \(\mu\) on \(T\) set
\[
 F(\mu)=\min_{z\in T}\mathbb E_{x\sim\mu}D(x,z).
\]
This functional is 1-Lipschitz for \(W\), by transporting to the
same center. Also \(F((\mu+\nu)/2)\ge(F(\mu)+F(\nu))/2\) by taking
the minimum after averaging.

Lemma~\ref{lem:sets} holds with the same \(K,M\) for every \(q\ge4\). We now fix \(a\) and then \(q\) by setting
\[
 a=1/(10^4 d K),\qquad q=\lceil100(M+3)/a\rceil .
\]
All subsequent lower thresholds on \(L\) may depend on these constants.
Fix a bundle from Lemma~\ref{lem:lift} with vertex laws \(\nu_v\) on \(T\). Let
\(\bar\nu\) denote their uniform average and set \(s=s_i\). Suppose
\begin{equation}\label{eq:3}
 \frac{1}{dn}\sum_{uv} W(\nu_u,\nu_v)\le (a/d)s.
\end{equation}

\begin{lemma}\label{lem:bundle}
If \(F(\bar\nu)>(M+1)s\), then fewer than \(n\) vertices
have \(F(\nu_v)\le4as\).
\end{lemma}

\begin{proof}
For any scalar values \(h_v\) and median \(m\) on this
bundle,
\begin{equation}\label{eq:4}
 \sum_v|h_v-m|\le\sum_{uv}|h_u-h_v|.
\end{equation}
Indeed, integrate the boundary inequalities for upper level sets
above the median and lower level sets below it. Each has at most
\(n\) vertices, and an edge contributes in total its absolute
difference. If at least \(n\) values \(F(\nu_v)\) are at most \(4as\),
use a lower median in \eqref{eq:4}. By \eqref{eq:3} and Lipschitz continuity the mean
of these values over all vertices is at most \(4as+as/2\le5as\).

Pick a minimizing center \(z_v\) for each law. For every edge,
\[
 D(z_u,z_v)\le F(\nu_u)+W(\nu_u,\nu_v)+F(\nu_v).
\]
Regularity gives mean center distance over edges at most \(11as\).
Partition the at most \(2n\) centers by Lemma~\ref{lem:sets}. The expected number
of crossing edges is at most \(11aKdn<n\). In a realization with
fewer than \(n\) crossings one part contains more than \(n\) vertices
counting multiplicity. Otherwise summing the boundary inequalities
would give at least \(2n\) incidences of crossing edges.
For one center \(z\) in that part the median of \(D(z_v,z)\) is
at most \(Ms\). Applying \eqref{eq:4} again bounds the mean by
\(Ms+11das/2\). Adding the mean \(F(\nu_v)\) gives
\(F(\bar\nu)\le(M+1)s\), a contradiction.
\end{proof}

\section{The instance and its fractional cost}\label{sec:instance}

Use \(V(G_1)\) as nonterminals, disjoint from the terminals
\((T,D)=(V(G_0),D_0)\). Two experiments specify all positive weights.
\[
\begin{array}{@{}lll@{}}
  \text{sampled objects}&\text{descent}&\text{cost contribution for }f\\[2pt]
  \text{edges}&Y_t\longrightarrow\cdots\longrightarrow Y_1=uv
       &\mathbb E D(f(u),f(v))\\
  \text{corners}&X_t\longrightarrow\cdots\longrightarrow X_1\longrightarrow X_0
       &\mathbb E D(f(X_1),X_0)/L
\end{array}
\]
Choose \(Y_t\) uniformly among edges of \(G_t\). The children of an
edge in \(G_{i+1}\) are all lifted edges on its \(q\) segments in \(G_i\).
Choose a uniform segment, then a uniform edge in it. Thus
\begin{equation}\label{eq:5}
 w_e=\Pr[Y_1=e],\qquad
 \Pr[Y_i=c\mid Y_{i+1}=e']=\frac{1}{q\,|J|}
 \quad(c\text{ in the lifted segment }J\text{ above }e').
\end{equation}
Here \(|J|\) is \(n\) or \(dn\), and a nonchild has probability zero.
Distinct old edges have disjoint child edge sets even when they share
a corner fiber. Thus all conditional averages below are with respect
to one finite probability tree.

Independently, choose \(X_t\) uniformly in \(V(G_t)\) and \(X_i\)
uniformly in the corner fiber over \(X_{i+1}\) down to \(G_0\).
Each terminal edge \((X_1,X_0)\) has weight its probability divided
by \(L\). The total weights in the two rows are one and \(1/L\).

\paragraph{Fractional assignment.}
Assign a nonterminal \(v\) the uniform law on its corner fiber in
\(G_0\). Each nonterminal edge admits a coupling along a path of length
\(q\) by composing one matching at each step. Each terminal edge has
transport distance at most \(HL\) by the fiber diameter bound. Thus
\begin{equation}\label{eq:6}
 E\le q+H.
\end{equation}
Also \(P>0\). Two distinct points of a corner fiber over a possible
value of \(X_1\) have positive-weight edges to that same nonterminal.
The triangle inequality on this two-edge path bounds its cost below
by the smaller weight times the distance between the two terminals.

\section{Integral cost by a stopped descent}\label{sec:descent}

Fix any integral map \(f:V(G_1)\to T\). For \(v\in G_1\) put
\(\nu_v=\delta_{f(v)}\). For each subsequent level, \(\nu_v\) is the
average of the laws on the corner fiber over \(v\) in the preceding
level. At the top, the average of all vertex laws is the law of
\(f(X_1)\), denoted by \(\nu_*\).

For an edge \(e=uv\) in \(G_i\) let \(\nu_e=(\nu_u+\nu_v)/2\).
Define \(A_e\) at the bottom by
\(D(f(u),f(v))/L\), and at every other level by the conditional mean
of \(A\) on its children under the chain in Section~\ref{sec:instance}. Let \(A_*\)
be the uniform mean at the top. The nonterminal part of the integral
objective is exactly \(L A_*\). For every edge we have
\begin{equation}\label{eq:7}
 W(\nu_u,\nu_v)\le s_i A_e.
\end{equation}
Equality holds at the bottom. To prove the induction step for a
parent in \(G_{i+1}\), let \(\lambda_0,\ldots,\lambda_q\) be the
uniform averages of child vertex laws on its successive layers.
The two end averages are the parent vertex laws by the corner
experiment. The edge experiment gives a different identity. On each segment
a uniform lifted edge has uniform endpoints on the respective layers.
Mixing couplings and using the induction hypothesis bounds
\(W(\lambda_{j-1},\lambda_j)\) by \(s_i\) times the mean child
\(A\) in that segment. Each segment has probability \(1/q\), including the two end matchings.
Thus the sum is bounded by \(q s_i A_e\),
which proves \eqref{eq:7}.

\subsection{Scalar variation down an entire subtree}\label{sec:variation}

The endpoint estimate \eqref{eq:7} by itself gives no bound on the spread of identical endpoint laws. To control spread within a law we compare two independent samples and test the labels against scalar functions.

For example, if both endpoint laws put half their mass on each of two
distant labels, transport across the edge is free. The indicator of one
label still has mean absolute difference \(1/2\) on two independent
samples. We must find the cost of this variation below the edge.

For any real function \(h\) on \(T\) let \(b_e(h)\) be the conditional
mean over bottom edges \(xy\) descending from \(e\) of
\[
 |h(f(x))-h(f(y))|/L .
\]
Write \(V_h(\mu)=\mathbb E|h(X)-h(Y)|\) for independent
\(X,Y\sim\mu\). The following estimate has no factor depending on
the number of generations.

\begin{lemma}\label{lem:scalar}
For every edge in \(G_i\),
\begin{equation}\label{eq:8}
 V_h(\nu_e)\le 4 s_i b_e(h).
\end{equation}
\end{lemma}

\begin{proof}
Use the pseudometric \(D_h(x,y)=|h(x)-h(y)|\) and its
transport cost \(W_h\). The proof of \eqref{eq:7} works verbatim with this
pseudometric and \(b_e(h)\). In particular for \(i\ge2\) the total
\(W_h\)-distance along the layer averages of the children of \(e\)
is at most \(s_i b_e(h)\). The mean law \(\bar\nu\) of the vertices
of \emph{any} internal bundle is therefore within \(s_i b_e(h)\) of
\(\nu_e\) in \(W_h\), by mixing couplings. Using two independent
copies of a coupling gives
\[
 V_h(\nu_e)\le 2s_i b_e(h)+V_h(\bar\nu).
\]

Choose an internal bundle minimizing the mean of \(b_c(h)\) over
its child edges \(c\), and call this mean \(b'\). Because the \(q\)
segments have equal probability,
\(b'\le q b_e(h)/(q-2)\le2 b_e(h)\).
For its vertices put \(m_v=\mathbb E_{\nu_v}h\). For uniform
independent vertices \(u,v\), using a median and \eqref{eq:4} gives
\[
 \mathbb E |m_u-m_v|
 \le \frac1n\sum_{xy\text{ in bundle}}|m_x-m_y|
 \le d s_{i-1} b'.
\]
Here \(|m_x-m_y|\le W_h(\nu_x,\nu_y)\). Also
\(\mathbb E_{\nu_v}|h-m_v|\le V_h(\nu_v)\) by averaging over an
independent second sample. Finally
\(V_h(\nu_{xy})\ge (V_h(\nu_x)+V_h(\nu_y))/4\) by retaining the
two same-endpoint cases. Regularity therefore gives
\[
 V_h(\bar\nu)\le d s_{i-1} b'+
 2\mathbb E_v V_h(\nu_v)
 \le d s_{i-1} b'+4\mathbb E_{c}V_h(\nu_c),
\]
where the last average is over that bundle. At \(i=1\),
\(V_h(\nu_e)=s_1 b_e(h)/2\). By induction the coefficient of
\(s_i b_e(h)\) in the bound at the next step is at most
\(2+2(d+16)/q\le4\). This proves \eqref{eq:8}.
\end{proof}

For any fixed partition, its separation indicator is half the sum
of the absolute differences of the part indicators. Thus \eqref{eq:8}
applies by summation and averaging to any random partition.
The minimizing bundle in the proof of \eqref{eq:8} may vary with the
indicator. Both sides of \eqref{eq:8} refer to the original law and edge
weights, independent of that choice.
In particular, if the separation probabilities satisfy
\(p(x,y)\le J D(x,y)/s_i\) on all of \(T\), then
\begin{equation}\label{eq:9}
 \mathbb E_{X,Y\sim\nu_e}p(X,Y)
 \le \frac{4s_i}{L}
 \mathbb E[p(f(x),f(y))\mid Y_i=e]\le 4J A_e,
\end{equation}
where \(X,Y\) are independent and \(xy=Y_1\) is the random bottom
edge. The partition may depend on the chosen
edge and its law. It is held fixed as a distribution when applying
\eqref{eq:8} throughout that subtree.

\subsection{Small balls and the absence of intermediate spread}\label{sec:balls}

The support of a descendant law can be much larger than \(2n\). The next partition uses a radius bound in place of the cardinality bound of Lemma~\ref{lem:sets}.
For any center \(z\in T\), scale \(s=s_i\) and ball
\(B_D(z,32as)\), there is a partition of the ball of diameter
at most \(as/4\) and pair separation probability at most
\((K/a)D(x,y)/s\). Here there is \emph{no restriction on the number of points of the ball}.

Indeed, round to \(G_{i-1}\) as in Lemma~\ref{lem:sets}. At each step the rounded
distance is at most the original distance divided by \(q\), plus
two, by projection and movement to the corners. Thus the entire
image lies in the ball of radius \(32aL+3\) about the rounded center.
The ball of radius \(64aL+6\) there has at most
\(\Delta^{64aL+7}\le n^{9/10}\) vertices for sufficiently large
\(L\). Its induced graph satisfies the forest hypothesis of Section~\ref{sec:partitions}
by Lemma~\ref{lem:lift}. Sample a forest and cut at depth residues modulo
\(m=\lfloor aL/16\rfloor\), which is at least \(aL/32\) for large
\(L\). For image pairs at distance at most \(32aL+3\) a shortest
path stays in the larger ball. Their separation probability is at
most \((C+32/a)/L\) times their distance. For greater distances this
bound is already at least one. Expected distance contraction gives
the asserted separation estimate on pulling back. The diameter is
at most
\[
 2m q^{i-1}+(HL+2q)\sum_{j=0}^{i-2}q^j
 \le s\left(a/8+\frac{H+2q/L}{q-1}\right)\le as/4
\]
since \(L\ge q\) suffices for the last inequality with our fixed \(q\).

Take any threshold
\[
 0<B_*\le \frac{a}{dq}.
\]
Only the upper endpoint will be needed for the strongest estimate.
Call an edge expensive if \(A_e>B_*\), and diffuse if
\(F(\nu_e)\ge a s_i\). Use one formal root with law \(\nu_*\),
value \(A_*\), children the edges of \(G_t\), and diffuse threshold
\(a q s_t\).

\begin{lemma}\label{lem:spread}
On every nonexpensive edge of \(G_i\), either
\(F(\nu_e)<a s_i\) or \(F(\nu_e)>4a s_i\).
\end{lemma}

\begin{proof}
Suppose \(as\le F(\nu_e)\le4as\), where \(s=s_i\).
Choose a minimizing center \(z\) and set \(h(x)=D(x,z)\).
For \(X\sim\nu_e\), put \(m_0=\mathbb E h(X)=F(\nu_e)\).
Since \(h\) is 1-Lipschitz, \eqref{eq:8} gives
\[
 \mathbb E|h(X)-m_0|\le4sB_*.
\]
On \(U=\{x:h(x)>16as\}\) the deviation exceeds \(12as\). Hence
\[
 \Pr[X\in U]\le B_* /(3a),\qquad
 \mathbb E[h(X)\mathbf{1}_U(X)]\le 6sB_* .
\]
The second bound uses \(h\le |h-m_0|+m_0\).

Extend the small-ball partition to all of \(T\) using an independent
uniform radius in \([16as,32as]\). Inside that radius keep the parts
of the ball partition, and put every outside point in a single new
part. The resulting separation probability is at most
\((2K/a)D(x,y)/s\) for every pair, by the probability of a threshold
crossing and the ball estimate. For independent \(X,Y\sim\nu_e\),
\eqref{eq:9} bounds the separation probability by \(8K B_*/a\).
When both avoid \(U\), their distance is at most \(as/4\) in a
common part and at most \(32as\) in any event. On the complementary
event use \(D(X,Y)\le h(X)+h(Y)\). By independence and a union bound
its contribution to mean distance is at most
\(2(6sB_*+m_0 B_* /(3a))\le16sB_*\). Consequently
\[
 F(\nu_e)\le \mathbb E D(X,Y)
 \le as/4+(256K+16)sB_* < as.
\]
The first inequality averages the center over \(Y\). The last uses
\((256K+16)/(dq)<3/4\).
This contradiction proves Lemma~\ref{lem:spread}.
\end{proof}

\subsection{Stopping at the first expensive edge}\label{sec:stopping}

\begin{lemma}\label{lem:stop}
At any diffuse parent which is not expensive, including
the root, the conditional probability of a child which is not diffuse
is at most
\begin{equation}\label{eq:10}
 d\,\Pr[\text{child is expensive}\mid\text{parent}].
\end{equation}
\end{lemma}

\begin{proof}
For an ordinary parent whose children belong to \(G_i\),
write \(s=s_i\). The mean \(A\) in any one segment is at most
\(qB_*\le a/d\). In particular every internal bundle satisfies \eqref{eq:3}.
From the proof of \eqref{eq:7} the sum of transport distances between
successive layer averages is at most \(qsB_*\). By joint convexity,
each internal bundle's uniform vertex law
\((\lambda_{j-1}+\lambda_j)/2\) is within \(qsB_*\) of the parent edge
law \((\lambda_0+\lambda_q)/2\). Its spread is therefore at least
\((a q-qB_*)s>(M+1)s\). At the root there is just
one expanding bundle with mean law \(\nu_*\). It also satisfies
these hypotheses with \(s=s_t\).

In any such bundle \(j\), put
\(S=\{v:F(\nu_v)\le 2as\}\). We have \(|S|<n\) by Lemma~\ref{lem:bundle}.
Every edge crossing the boundary of \(S\) is expensive. Indeed, for
a nonexpensive edge \(c=uv\), \eqref{eq:7} and mixing give
\(W(\nu_u,\nu_c),W(\nu_v,\nu_c)\le B_*s/2\).
By Lemma~\ref{lem:spread} and Lipschitz continuity of \(F\), both endpoints
are in \(S\) or both are outside. Thus expansion gives
\(|S|\le dn p_j\) where \(p_j\) is the expensive fraction of the bundle.
A child which is not diffuse has both endpoint spreads below \(2as\),
by the averaging inequality for \(F\). For layer \(\ell\) let \(x_\ell\) be the fraction of vertices
in that layer whose spread is at most \(2as\). On every internal
segment \(j\), the estimate on \(|S|\) reads
\[
 x_{j-1}+x_j\le d p_j.
\]
A uniform edge of segment \(j\) has uniform endpoints, so the
nondiffuse fraction is at most \(\min(x_{j-1},x_j)\). Charge the
first matching to segment \(2\). Their combined nondiffuse fractions
are at most \(x_1+\min(x_1,x_2)\le x_1+x_2\le d p_2\).
The last matching pairs in the same way with segment \(q-1\).
These two internal segments are distinct since \(q\ge4\). Summing and
dividing by \(q\) proves \eqref{eq:10}. At the root the single
bundle already gives the bound.
\end{proof}

\paragraph{Disjoint stopping events.}
If the root is diffuse, we claim that \(A_*\ge B_* /(d+1)\).
This holds immediately when \(A_*>B_*\). Otherwise stop at the
first expensive edge or the first nondiffuse edge, giving priority to
expense in a tie. A bottom edge of cost \(A_e\le B_*\) has
\(F(\nu_e)=D(f(u),f(v))/2\le B_*L/2<aL\), so every path stops.

Let \(p\) be the probability of stopping for expense. Multiply
\eqref{eq:10} by the probability of each continuing history and sum.
Every expensive next edge then contributes to exactly one stopping
history, so \(1-p\le dp\). For a history ending at the first expense,
the conditional mean of the bottom value is \(A_e>B_*\).
These histories are disjoint, and the bottom value is nonnegative.
Consequently \(A_*\ge pB_*\ge B_* /(d+1)\).
No union bound over the height enters this estimate.

\paragraph{Spread at the root.}
It remains to justify diffusion at the root when terminal cost is
small. For independent copies of the terminal experiment, their
endpoints \(X_0,X'_0\) satisfy
\[
 D(X_0,X'_0)\ge q^t D_t(X_t,X'_t)
\]
by \eqref{eq:1} at the corners repeatedly. A ball of radius \(L/16\) in
\(G_t\) has at most \(d^{1+L/16}\le n\) vertices for large \(L\).
Consequently the expected terminal distance is at least
\(q^t L/32\). Half that lower bound applies to the mean distance
to any single center, by the triangle inequality. If the terminal
part of the objective is less than \(q^t/128\), coupling \(X_0\)
to \(f(X_1)\) gives
\[
 F(\nu_*)\ge q^t L/64-\mathbb E D(X_0,f(X_1))
 > q^t L/128\ge a q s_t.
\]
So either the terminal cost is at least \(q^t/128\) or the nonterminal
cost is at least \(LB_* /(d+1)\). Since \(q^{t-1}\ge L\) and \(q/128>a/(dq(d+1))\), taking
\(B_*=a/(dq)\) gives
\begin{equation}\label{eq:11}
 I\ge \frac{aL}{dq(d+1)}=\Omega(L).
\end{equation}

\section{Parameters, padding the terminal count and excluded minors}\label{sec:counts}

\noindent\emph{Completion of the proof of Theorem~\ref{thm:gap}.}
Let \(k_0=|V(G_0)|\). Every step multiplies vertex count by at least
\(n\) and at most \(n(1+qd)\), by the degree bound and the number
of subdivision vertices. Thus
\[
 2n^{t+1}\le k_0\le 2n[n(1+qd)]^t .
\]
In particular \(\log k_0=\Theta(L\log L)\) as \(L\to\infty\). The constants
include the fixed \(q\). Equations \eqref{eq:6} and \eqref{eq:11} give the stated bound
for this sequence.

For any sufficiently large integer budget \(b\), take the largest
integer \(L\) with \(2n[n(1+qd)]^t\le b\). This choice exists for
large \(b\) and tends to infinity. The logarithm of the upper
envelope at \(L+1\) is still \(O(L\log L)\), so
\(L=\Theta(\log b/\log\log b)\). To obtain exactly \(k\)
terminals take \(b=k\) and add isolated terminals to the cost graph,
attaching each as a unit leaf at one old terminal in the metric graph.
The old fractional solution extends, and mapping all new leaves to
their attachment is nonexpansive and fixes old terminals. No integral solution improves. The original positive two-edge path
remains, so both denominators stay positive. This proves the first assertion for every large
\(k\).

For the minor assertion use \(b=\lfloor(r-1)/2\rfloor\) without
padding. The entire cost graph has at most \(2k_0<r\) vertices and
the terminal metric graph has \(k_0<r\). A minor cannot increase
vertex count. The same estimates now give the minor-free lower bound. This argument uses only vertex counts and leaves the size of the largest clique minor undetermined.\hfill\(\square\)

\section{Upper bounds and the two meanings of minor exclusion}\label{sec:upper}

There are two distinct hypotheses. One can exclude \(K_r\) in the cost graph or in a graph whose shortest-path metric restricts to \(D\) on \(T\). Under either hypothesis we first give a self-contained \(O(r)\) bound. The skeleton
argument is based on Abraham, Gavoille, Gupta, Neiman and Talwar~\cite{AGGNT}.
The sharper logarithmic conclusion is stated separately as a
consequence of Conroy and Filtser~\cite{CF}.

\subsection{A self-contained partition bound}\label{sec:skeleton}

We may discard loops and retain just a shortest edge in each parallel
class before subdividing. This preserves shortest-path distances and
cannot introduce a minor. For a graph of positive lengths excluding \(K_r\), \(r\ge3\), and a
scale \(s>0\), there is a random partition of weak diameter at most
\(6s\) cutting every ball of radius \(b\) with probability at most
\(O(r)b/s\). Weak diameter uses the original graph distances. A ball is cut if it meets more than one part.

Set \(\lambda=16r/s\). Subdivide so every edge has length at most
\(1/\lambda\). This preserves old distances and minor exclusion.
For the latter fact, a degree-two subdivision vertex on its own
cannot be a model branch set of a clique of order at least four.
Otherwise smooth it out of the branch set containing it, restoring
the original edge, which preserves connectivity and any required
adjacency. For \(r=3\) the graphs are forests, unchanged in acyclicity
by subdivision. It suffices to restrict the resulting partition back.

\paragraph{Carving connected regions.}
Recursively work in one residual connected component at a time.
Previously carved regions neighboring it are connected and pairwise
adjacent. Choose a root in the component and take the union \(S\) of
shortest paths inside it from the root to one neighboring vertex
in the component for each such region. Use the root alone if there
are none. Carve all vertices within residual distance \(U\) of \(S\),
where \(U\) has fresh density
\(\lambda\exp(-\lambda u)/Z\) on \([0,s]\),
\(Z=1-\exp(-\lambda s)\). This carves a connected region adjacent
to all previous neighbors, proving the invariant by induction.
Contracting the previous neighbors and the current component shows
there are at most \(r-2\) previous neighbors.

\paragraph{Expected change in the potential.}
Fix a vertex \(x\) and follow its component until capture. For every
neighboring region let \(z\) be the shortest distance from \(x\)
through the component to that region, including the last edge.
Use potential \(\Phi=\sum\exp(-\lambda z)\), and set it to \(8r\)
after capture. Write \(h\) for the current distance to \(S\).
A previous summand can be lost or decreased only if its witnessing
path meets the carving, which requires \(U\ge h-z\). Its expected
loss is thus at most \(\exp(-\lambda h)/Z\), counting the old sum as
lost at capture. Indeed,
\(\exp(-\lambda z)\Pr[U\ge h-z]\le\exp(-\lambda h)/Z\), also
when \(h-z\) lies outside the sampling interval. If \(U<h\), the new region is a neighbor at distance
at most \(h-U+1/\lambda\) by following a shortest path to \(S\).
Indeed, the last vertex on this path before entry into the carved region has residual distance greater than \(U\) from \(S\), and the next edge has length at most \(1/\lambda\).
The new summand contributes at least
\[
 \int_0^{\min(h,s)} \exp(-\lambda(h-u)-1)
 \frac{\lambda\exp(-\lambda u)}{Z}\,du
 =\frac{\lambda\min(h,s)}{\mathrm e}\frac{\exp(-\lambda h)}{Z}
\]
in expectation. Including the capture probability and the losses from old summands gives the conditional drift lower bound
\[
 \mathbb E[\Phi_{\mathrm{next}}-\Phi]\ge
 \frac{\exp(-\lambda h)}{Z}
 \left[\frac{\lambda\min(h,s)}{\mathrm e}-r+
 8r\big(1-\exp(-\lambda(s-h))\big)_+\right].
\]
Here the positive part applies to the parenthesis. For \(h\ge s/2\)
the first term in brackets is at least \(8r/\mathrm e\). For
\(h<s/2\) the last term exceeds \(2r\). Hence the bracket is at
least \(r\). Telescoping over the finitely many steps gives
\(\mathbb E\sum\exp(-\lambda h)/Z\le8\), summed before capture.

Until a ball around \(x\) is first touched its shortest paths from
\(x\) survive inside this component. A partial first touch requires
\(|U-h|\le b\), of conditional probability at most
\(2\lambda b\exp(\lambda b)\exp(-\lambda h)/Z\).
This proves the desired order of cut probability for the carving
when \(b\le1/\lambda\). For larger \(b\) the trivial bound suffices.

\paragraph{Diameter control.}
Refine each region using the component metric at its carving. On
each of its at most \(r\) paths (including a lone root as a trivial path) take a maximal set of points at mutual
distances greater than \(s\). Every region vertex lies within \(2s\)
of a selected point. In a fixed order assign vertices to the first
such point within a common uniform radius in \([2s,3s]\). Each part
has weak diameter at most \(6s\). Given an intact ball with
\(b\le1/\lambda\), the relevant points are within \(4s\) of \(x\).
There are at most nine per path, since the paths are geodesic in
the component metric. A partial hit by any point requires a radius
in an interval of length at most \(2b\). A union bound proves the
partition claim.

\subsection{Rounding on the cost graph}\label{sec:cost}

Let \(d'\) be any pseudometric feasible for \(P\). Give cost edges
length \(d'(u,v)\), contracting zero lengths. In each connected
component the resulting path metric \(m\) dominates \(d'\) and equals
it on cost edges. In particular it dominates \(D\) on terminal pairs.
No two different terminals are contracted. Assign components without
terminals constantly. For other components set \(h(v)=m(v,T)\).
Points of height zero are assigned to their terminal.

For positive heights, choose a shared uniform shift in \([0,1)\)
and group heights into bands \([A,2A)\) with \(A=2^{j+\mathrm{shift}}\),
\(j\in\mathbb Z\). Suppose one has partitions of diameter at most
\(A\) separating pairs with probability at most \(\beta m(u,v)/A\).
Use a fresh partition at each occupied band, restrict to that band,
and for each part assign all points to a nearest terminal of one
representative. Every point moves at most \(3h(v)\) in \(m\).

For an edge of length \(b\), write \(h\) for the smaller height.
The larger is at most \(h+b\). If \(b\ge h\) the triangle inequality
bounds the objective distance by \(O(b)\), also for two zero heights.
Otherwise the probability of different bands is at most
\(\log(1+b/h)\le b/(h\ln 2)\), and within a common band the
conditional split probability is at most \(2\beta b/h\).
The terminal distance is always \(O(h)\) in this latter regime.
Summing expectations gives \(I\le O(1+\beta)P\). Zero-length contractions
and taking subgraphs preserve exclusion.

Section~\ref{sec:skeleton} gives \(\beta=O(r)\) by setting \(s=A/6\). This proves
a bound independent of \(k\) without external results. More sharply,
\cite[Theorem~2]{CF} states that at diameter \(A\), balls of radii
\(\gamma A\) for \(0\le\gamma\le\delta\), with absolute \(\delta>0\),
are intact with probability at least
\(\exp(-O(\log r)\gamma)\). Using \(1-\exp(-u)\le u\) for small
radii and probability at most one otherwise gives \(\beta=O(\log r)\).
Thus \(I\le O(\log r)P\) for a minor-free cost graph by that theorem.

\subsection{Minor-free terminal metric}\label{sec:terminal}

Suppose instead that \(D\) is the restriction to the terminals of a
shortest-path metric on a graph excluding \(K_r\). The graph may have
additional vertices. Contract zero lengths first. Conroy and
Filtser~\cite[Section~6]{CF} already give the \(O(\log r)\) application
for this terminal metric via Lee and Naor~\cite{LN}. We detail the LP
comparison. Use the same bands with \(h(v)=d'(v,T)\), fixing each
point of height zero to its unique terminal.
For diameter \(A\) suppose terminal balls of radius \(b\) are cut with
probability at most \(\beta b/A\), \(\beta\ge1\). This is preserved by
restriction from the realizing graph. In a band \([A,2A)\) repeatedly
sample independent terminal partitions at diameter \(16\beta A\)
and independent uniform thresholds \(U\in[3A,4A]\).
Assign each still unassigned vertex if all terminals within \(U\)
of it belong to one part, using a common fixed representative of
that part in this trial. A nearest terminal is always eligible and every eligible terminal lies
within \(6A\) of it. Each vertex succeeds with probability at
least \(1-6/16\), by padding at its nearest terminal. Every assignment
moves the vertex by at most \((4+16\beta)A\) in \(d'\).

For a pair in a common band at distance \(b<A\), the terminal sets
within the thresholds share a nearest terminal of the first point.
Thus simultaneous successes agree. Conditional on the partition,
both tests ask whether \(U\) is less than the distance to the
complement of this terminal's part. The two distances differ by at
most \(b\), or both are infinite. The probability of a one-sided
success in that trial is at most \(b/A\). The expected number of
trials until the first success of either is at most two, so the
separation probability is at most \(2b/A\), also sufficient for
\(b\ge A\). All vertices are assigned almost surely since there are
finitely many. With the same band calculation as above, the expected
distance is \(O(\beta)b\). Taking \(\beta=O(r)\) from Section~\ref{sec:skeleton} or \(\beta=O(\log r)\) from~\cite{CF} yields the two asserted bounds.

\subsection{General comparison}\label{sec:general}

For completeness we give the scale averaging argument of~\cite{FHRT} for general terminal metrics. Use the bands of Section~\ref{sec:terminal}, put
\(J=\max(2,\log k)\), and in each band choose a uniform random ordering
of the terminals and independently a radius with density
\(1/(u\ln J)\) on \([2A,2AJ]\). Assign to the first terminal within
the radius. The expected movement, conditional on the band, is at
most \(2A(J-1)/\ln J\). Conditional on the shift, the expected movement of either point is at most \(2(J-1)/\ln J\) times its height. For \(b\ge h\) the sum of heights is at most \(3b\), so the triangle inequality gives an expected cost of \(O(bJ/\ln J)\). For \(b<h\) the sum is at most \(3h\) and the probability of different bands is at most \(b/(h\ln 2)\). Before averaging over shifts, the conditional expected distance is at
most \(b+6h(J-1)/\ln J\) in this case. Multiplication by the band
separation probability gives \(O(bJ/\ln J)\).

In a common band and for \(b<h\), order the terminals by the minimum
of their distances to the two points, breaking ties arbitrarily.
For terminal number \(j\) to be the first in the union of their
radius balls and separate the pair, the radius must lie between its
two distances, an interval of length at most \(b\). Conditional on
such a radius its chance to come first is at most \(1/j\). The
resulting distance is at most \(2u+b\le3u\). Integration and summation
give at most \(3b(1+\ln k)/\ln J\). Points of height zero are treated
as before. Thus the upper bound is \(O(\log k/\log\log k)\) for large
\(k\). All these rounding estimates apply also with \(E\) in place
of \(P\).

\section{Gaps at a prescribed aspect ratio}\label{sec:aspect}

The two LPs respond differently to increasing every nonzero terminal
distance by the same amount. In the metric LP we can move each
terminal to the end of a new leaf edge. In the earthmover LP any
transport between disjoint supports pays the full increase. To keep
that cost small we will choose a coarser level of the lift at which
to assign distributions.

\begin{theorem}\label{thm:aspect}
Let \(\Gamma_E(k,R)\) and \(\Gamma_P(k,R)\) be the suprema of \(I/E\)
and \(I/P\), respectively, over instances with exactly \(k\) terminals
and terminal aspect ratio at most \(R\). Uniformly for \(k\ge4\) and
\(R\ge1\), with absolute implicit constants,
\[
 \Gamma_E(k,R)\asymp\min\{g(k),\sqrt R\},\qquad
 \Gamma_P(k,R)\asymp\min\{g(k),R\}.
\]
One instance attains both lower bounds up to absolute constants.
\end{theorem}

\begin{proof}
\noindent\emph{Rounding with bounded distances.}
Section~\ref{sec:general} supplies both \(O(g(k))\) bounds, enlarging
the constant on bounded \(k\) if necessary. Scale \(D\) so that all
nonzero distances are in \([1,R]\). For the metric LP, use a common
uniform radius in \([1/8,1/4]\). Assign a point to the unique terminal
within the radius in the extending pseudometric, or to a fixed default
terminal if none exists. This fixes the terminals. For a pair at
distance \(b<1/2\), two different nearby terminals are impossible.
The distances to the nearest terminal differ by at most \(b\), so
the separation probability is at most \(8b\). The same bound is
trivial for larger \(b\). The expected cost is therefore at most
\(8R P\) when applied to an optimal extension.

We give a direct proof of the \(O(\sqrt R)\) earthmover bound
of~\cite{KKMR}, using shared proposals as in the rounding of Kleinberg
and Tardos~\cite{KT}. Put \(s=\sqrt R\) and
\(h_x(\mu)=W(\mu,\delta_x)\), so that \(F(\mu)=\min_x h_x(\mu)\).
Draw a shared uniform threshold in \([s,2s]\). Laws with \(F\) above
it receive one default terminal. For every other law use the weights
\[
 p_\mu(x)=\mu(x)\left(1-\frac{h_x(\mu)}{8s}\right)_+.
\]
Their sum is at least \(1/2\), since
\(\sum_x\mu(x)h_x(\mu)\le2F(\mu)\le4s\) by the triangle inequality
through a minimizing center. Independently of the threshold, use a common sequence of independent
proposals, each consisting of a uniform terminal \(x\) and an
independent uniform \(u\in[0,1]\). A law takes the first \(x\) for
which \(u<p_\mu(x)\). This terminates almost surely and fixes point masses.

Consider laws \(\mu,\nu\) at transport distance \(b\). The probability
that exactly one receives the default by the threshold test is at most
\(b/s\), contributing at most \(Rb/s=sb\). If both pass, condition on
the threshold. At the first proposal accepted by either law, the
probability of just one acceptance is
\[
 \frac{\sum_x|p_\mu(x)-p_\nu(x)|}{\sum_x\max\{p_\mu(x),p_\nu(x)\}}
 \le 2\left(2b+\frac{b}{8s}\right).
\]
Indeed, \(\sum_x|\mu(x)-\nu(x)|\le2b\) since off-diagonal transport
costs at least one per unit, and \(|h_x(\mu)-h_x(\nu)|\le b\).
In one trial the numerator divided by \(k\) is the probability of
one acceptance, and the denominator divided by \(k\) is that of at
least one. Repeating after joint failures gives the displayed ratio. A joint acceptance gives the same label. Any accepted labels \(x,y\)
satisfy \(D(x,y)\le h_x(\mu)+b+h_y(\nu)\le16s+b\).
Consequently the conditional expectation is at most
\(16s\min\{1,5b\}+b=O(sb)\). Summing over edges proves the claim.

\medskip
\noindent\emph{Changing the terminal metric on a fixed cost graph.}
Take the construction at index \(L\), padded as in Section~\ref{sec:counts}
to any allowed number of terminals. Denote the padded metric by \(D\).
For \(0\le h\le L\), set
\[
 D^{(h)}(x,y)=D(x,y)+2h\mathbf 1_{\{x\ne y\}},
\]
and write \(I_h,E_h,P_h\) for the corresponding optima. We will show
\begin{equation}\label{eq:interpolate}
 I_h\asymp L,\qquad P_h\asymp1,\qquad E_h\asymp\sqrt{1+h}.
\end{equation}
The constants are independent of the number of extra terminals.

Write \(b_j\) for the diameter of \(G_j\). Each projected point can
reach an old vertex in at most \(q\) steps. By \eqref{eq:1},
\[
 b_j\le q b_{j+1}+2q+HL,\qquad
 b_0\le q^t\left(HL+\frac{2q+HL}{q-1}\right),
\]
using \(b_t\le HL\). Since \(q^t\le q^2 L\), even after padding we have
\(\operatorname{diam}D\le C_0 L^2\) for some absolute \(C_0\ge2\).
The minimum nonzero distance of \(D\) is one. Thus the aspect ratio
of \(D^{(h)}\) is at most \(1+C_0L^2/(1+2h)\).

Increasing distances preserves the integral lower bound~\eqref{eq:11}.
A constant assignment of the nonterminals costs at most
\((C_0L^2+2h)/L\). For \(P_h\), start from a pseudometric of cost at
most \(q+H\) extending \(D\). Add \(h\) per terminal endpoint to
every off-diagonal entry. This amounts to attaching leaves of length
\(h\) at all terminals and using the leaves as terminals. The cost
increases by exactly \(h/L\), since there are no cost edges between
terminals. Conversely, conditional on \(X_1\), two independent choices
of \(X_0\) are uniform in the same fiber of size \(n\). A ball of
radius \(L/16\) in \(G_0\) has at most
\(\Delta^{1+L/16}\le n/2\) vertices for large \(L\). Padding does not shorten old distances, so their expected
distance is at least \(L/32\). The triangle inequality through \(X_1\)
forces the terminal contribution to every feasible extension to be
at least \(1/64\).

\medskip
\noindent\emph{Choosing a level for the earthmover assignment.}
The square-root rounding bound just proved and the aspect ratio
estimate imply \(E_h\gtrsim\sqrt{1+h}\). For the reverse inequality,
let \(\sigma_j(v)\) be the distribution on \(G_0\) obtained from
\(v\in G_j\) by descending through uniform corner fibers. For
\(v,w\in G_j\),
\[
 W_D(\sigma_j(v),\sigma_j(w))\le q^j D_j(v,w).
\]
At one step, lifting a subdivided shortest path by fixed matchings
gives a bijection of the corner fibers, of cost at most \(q D_j(v,w)\)
per pair. A uniform start therefore gives a uniform end. Repeat
conditionally on each resulting pair to get the stated marginals.
Couple equal vertices identically. For distinct vertices the surcharge in
\(D^{(h)}\) is at most \(2h\), and \(D_j(v,w)\ge1\). Thus
\[
 W_{D^{(h)}}(\sigma_j(v),\sigma_j(w))
 \le (q^j+2h)D_j(v,w).
\]

Choose the least \(j\ge1\) with \(Q=q^{j-1}\ge\sqrt{1+h}\).
Then \(j\le t\) since \(q^{t-1}\ge L\), and \(Q<q\sqrt{1+h}\).
Compose the random projections of Section~\ref{sec:graphs} from
\(G_1\) to \(G_j\) to get a map \(\pi\), using the identity for
\(j=1\). Give each nonterminal \(v\) the law
\(\mathbb E_\pi\sigma_j(\pi v)\), keeping point masses at terminals.
On a nonterminal edge use the same map at both ends before coupling.
Mixing these plans and using expected contraction bounds the cost by
\[
 (q^j+2h)/Q=q+2h/Q .
\]
For a terminal edge the projection sends \(X_1\) to \(X_j\) with
certainty, since every step starts at a corner. Both \(X_0\) and any
sample from \(\sigma_j(X_j)\) descend from that vertex. Iterating
\eqref{eq:1} at corners bounds their distance in \(D^{(h)}\) by
\(HL(1+q+\cdots+q^{j-1})+2h\).
With the weights in Section~\ref{sec:instance} this gives \(E_h\le q+2h/Q+O(Q)+2h/L=O(\sqrt{1+h})\), proving
\eqref{eq:interpolate}.

\medskip
\noindent\emph{Meeting both budgets.}
Let \(L_k\) be the largest index allowed by the envelope in
Section~\ref{sec:counts} with budget \(k\). When \(\min\{g(k),R\}\)
is sufficiently large, take
\[
 L=\min\{L_k,\lfloor R/C_0\rfloor\},\qquad
 h=\lceil C_0 L^2/R\rceil.
\]
We have \(h\le L\), and the aspect ratio is at most \(1+R/2\le R\).
The envelope is increasing and \(L_k\asymp g(k)\). Thus on one instance
\[
 \frac{I_h}{P_h}\asymp L\asymp\min\{g(k),R\},\qquad
 \frac{I_h}{E_h}\asymp\frac{L}{\sqrt{1+h}}
 \asymp\min\{g(k),\sqrt R\}.
\]
The last step uses \(1+h\asymp 1+L^2/R\) and \(R\ge\sqrt R\).
For bounded \(\min\{g(k),R\}\), a uniform terminal metric with one
positive edge between terminals gives ratio one for both LPs.
\end{proof}

In particular, taking \(L=L_k\) and \(h=L\) gives
\(I_h/P_h\asymp g(k)\) and \(E_h/P_h\asymp\sqrt{g(k)}\) on the same
instances. This is the smallest possible order of \(E/P\) among instances with
aspect ratio \(O(g(k))\) and \(I/P=\Omega(g(k))\). Indeed,
\(E/P=(I/P)/(I/E)\) and \(I/E=O(\sqrt{g(k)})\) in this range.

\paragraph{Adding both minor exclusions.}
For large \(r\), use budget \(\min\{k,\lfloor(r-1)/2\rfloor\}\) in
Section~\ref{sec:counts} and then pad to \(k\) terminals. Isolated vertices
in the cost graph and leaves realizing the padding and \(D^{(h)}\)
in the metric graph preserve exclusion of \(K_r\).
Thus both lower bounds hold with \(g(\min\{k,r\})\) in place of \(g(k)\).
A star suffices in the uniform case. For \(k\ge r\), this gives matching
order \(\sqrt R\) for \(I/E\) when \(R\le g(r)^2\), and order \(R\)
for \(I/P\) when \(R\le g(r)\).

\section{Conditional hardness for fixed terminal metrics}\label{sec:hardness}

By Manokaran, Naor, Raghavendra and Schwartz~\cite[Theorem~1.3]{MNRS},
under the Unique Games Conjecture it is NP-hard to approximate
0-Extension for a fixed finite terminal metric strictly better than
its earthmover gap. For each sufficiently large fixed \(k\), the
metric of Theorem~\ref{thm:gap} therefore gives hardness within
\((c/2)g(k)\). More generally, fix \(k,R\) with
\(\min\{g(k),\sqrt R\}\) sufficiently large. The metric of
Theorem~\ref{thm:aspect} gives hardness within
\(c_2\min\{g(k),\sqrt R\}\) for an absolute \(c_2>0\) strictly below
the lower-bound constant. The witnesses have rational costs and
integer distances. The reduction keeps the terminal metric.
We claim neither uniformity in \(k\) nor hardness for minor-free cost graphs. The LP bounds use no complexity conjecture.

\section*{Verification scope}
The Python companion tests constants and individual steps on finite
examples, including transport between corner descendants and the
shared-proposal calculation. The examples do not establish existence
of the lifts or the asymptotic estimates.

The Lean 4 companion proves scalar variation on finite subdivision trees
and compares the LPs conditional on a family of geometric models.
It does not construct that family or establish the uniform lift and
partition estimates. Its stopping argument uses a smaller threshold
and a weaker constant. The sharper charge, the rounding proofs and
Theorem~\ref{thm:aspect} are analytic.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}